\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Synchronous reconstruction of probability measures from two-point distributions},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\PP}{\mathcal P}
\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf 1}
\newcommand{\av}[1]{\frac{1}{#1}\sum_{j=1}^{#1}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\begin{document}
\title[Synchronous reconstruction from two-point distributions]{Synchronous reconstruction of probability measures from two-point distributions}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems developed the mathematical arguments and wrote the proofs and source under the contributor's supervision.
OpenAI ChatGPT produced the initial two-point criterion, comparison of arities, compactness arguments and examples.
The subspace application also draws on earlier AI-assisted project notes.
OpenAI Codex prepared this manuscript, developed the conditional comparison and sharpness argument, checked the literature and supplied finite tests and a partial Lean verification.
The proofs have not been independently refereed.}

\begin{abstract}
    For a complete metric space we ask when each Radon probability measure with finite $p$-th moment can be assigned a random point on one common probability space.
    The assignment fixes point masses and bounds the expected cost of its outputs by the cost of every coupling of the inputs.
    We prove that such an assignment exists if and only if it exists for uniform two-point distributions.
    The result holds simultaneously for any family of nonnegative lower semicontinuous costs on finite products, including the $p$-th powers of the metrics, where $1\le p<\infty$.
    In particular the assignment is a contraction from $W_p$ to $L^p$ and can be required to commute with prescribed maps.
    We construct symmetric operations on finite lists and bound their error by the expected transport cost to an independent empirical measure.
    For the construction starting with a fair choice between minimum and maximum on the real line this bound is an equality for every list and every law with finite $p$-th moment.
    We also give a criterion in terms of finite systems of inequalities and tightness, and apply the result to fixed points, trees and random subspaces.
\end{abstract}

\subjclass[2020]{Primary 49Q22. Secondary 60B05, 54H25, 90C27}
\keywords{Wasserstein distance, contractive barycenter, coupling, symmetric mean, fractional polymorphism, tightness, fixed point}
\maketitle

\section{The two-point principle}

Consider three probability measures, each on a different metric space.
Suppose that one has found a coupling of small cost for each of the three pairs, with a different cost for each pair.
There need not be a joint distribution with these three two-dimensional marginals.
Can we nevertheless produce three random points on one probability space satisfying all three cost bounds, each point determined by its own input measure and a common random parameter?
We allow the laws of the points to change, subject to the condition that a point mass always gives back its point.

The distinction already matters on a tree consisting of a center and three leaves.
With the graph metric, the uniform law on the ends of an edge cannot be sent to a single vertex within distance $1/2$ of both ends.
A random choice of a middle vertex, with ties decided by one common color, works for all pairs at once.
We shall see that this suffices for arbitrary measures, even if the tree is infinite.

\subsection*{Setting}
Fix $1\le p<\infty$ and a set of nonempty complete metric spaces.
We allow labelled copies of the same space and write $X$ for a typical member.
Let $\PP_p(X)$ denote the Radon probability measures on $X$ with finite $p$-th moment.
We use Radon couplings and the Wasserstein distance $W_p$.
The elements of $L^p(\Omega;X)$ are strongly measurable maps with finite $p$-th moment, modulo almost sure equality, with metric
$$
    d_{p,\Omega}(Z,Z')=\bigl(\E d_X(Z,Z')^p\bigr)^{1/p}.
$$
The probability space $\Omega$ will be part of the construction.

Fix a set of nonnegative lower semicontinuous costs
$$
    \varphi\colon X_1\times\cdots\times X_l\to[0,\infty],\qquad 1\le l<\infty .
$$
A space may occur more than once.
We require that the costs include $c_X(x,y)=d_X(x,y)^p$ on each $X\times X$.
A closed relation is represented by the cost which is zero on it and infinite elsewhere.

A \emph{synchronous reconstruction} consists of maps
$$
    Q_X\colon\PP_p(X)\to L^p(\Omega;X),\qquad Q_X\delta_x=x ,
$$
on the same $\Omega$, such that for every cost $\varphi$ and every coupling $\pi$ of $\mu_i\in\PP_p(X_i)$,
\begin{equation}\label{eq:all}
    \E\varphi(Q_{X_1}\mu_1,\ldots,Q_{X_l}\mu_l)\le\int\varphi\,d\pi .
\end{equation}
Thus the coupling on the right can change from one test to the next.
Taking the infimum for $c_X$ gives
\begin{equation}\label{eq:contract}
    d_{p,\Omega}(Q_X\mu,Q_X\nu)\le W_p(\mu,\nu).
\end{equation}
Including the graph of a continuous map $T\colon X\to Y$ gives $Q_Y(T_*\mu)=T\circ Q_X\mu$ whenever $T_*\mu\in\PP_p(Y)$.
Indeed one uses the coupling given by the graph.
Conversely this identity implies \eqref{eq:all} for the graph cost.

Here is the local condition.
There are symmetric maps $F_X\colon X^2\to L^p(\Omega_0;X)$ with $F_X(x,x)=x$ such that
\begin{equation}\label{eq:two}
    \E\varphi\bigl((F_{X_i}(x_i,y_i))_{i=1}^l\bigr)
    \le\tfrac12\bigl(\varphi(\mathbf x)+\varphi(\mathbf y)\bigr)
\end{equation}
for every cost and all columns $\mathbf x,\mathbf y$ in its domain.
The same random parameter is used in each row.
In particular symmetry holds as an equality in $L^p$.

\begin{theorem}\label{th:main}
    A synchronous reconstruction exists if and only if \eqref{eq:two} holds with symmetric idempotent maps on one probability space.
    A countable product of copies of that space suffices for the reconstruction.
    In particular deterministic maps give deterministic outputs.
\end{theorem}

Restriction of \eqref{eq:all} to uniform two-point distributions, allowing repetitions, gives \eqref{eq:two} by using the two columns with equal probabilities.
Thus even for costs of more than two variables it suffices to test couplings supported on two equally weighted columns.
For the metric alone, symmetry allows both matchings between two pairs, and the cheaper one realizes the transport cost.

The theorem concerns existence.
It does not prescribe the values of $Q_X$ on pairs in terms of the given $F_X$.
Section \ref{sec:line} computes a positive discrepancy for our construction even on a space with two points.

\subsection*{A quantitative form}
For $u=(u_1,\ldots,u_n)$ write $\nu_u=n^{-1}\sum_{j=1}^n\delta_{u_j}$.
Let $\widehat\mu_m$ be the empirical measure of $m$ independent observations of law $\mu$.
For each size we use one random operation on all lists.
We suppress the subscript $X$ when the space is clear.

\begin{theorem}\label{th:sample}
    Starting with \eqref{eq:two}, we can construct $Q$ as in Theorem \ref{th:main} together with symmetric idempotent maps $G_{n,X}\colon X^n\to L^p(\Omega;X)$, with $G_1$ the identity and $G_2=F$, such that
    \begin{equation}\label{eq:columns}
        \E\varphi\bigl((G_{n,X_i}(x_i^1,\ldots,x_i^n))_{i=1}^l\bigr)
        \le \av n\varphi(\mathbf x^j)
    \end{equation}
    for every cost and every list of columns.
    For each $m\ge1$, $v\in X^m$ and $\mu\in\PP_p(X)$,
    \begin{equation}\label{eq:sample}
        \E d_X(G_m(v),Q_X\mu)^p
        \le \E W_p(\nu_v,\widehat\mu_m)^p .
    \end{equation}
    For $X=\R$ with its usual metric and $F$ choosing the minimum or the maximum with equal probabilities, the construction gives equality in \eqref{eq:sample} for every $m,v,\mu$.
\end{theorem}

The right side of \eqref{eq:sample} involves only ordinary sampling.
Its $p$-th root is at most $W_p(\nu_v,\mu)+e_m(\mu)$, where
$$
    e_m(\mu)=\bigl(\E W_p(\widehat\mu_m,\mu)^p\bigr)^{1/p}\to0 .
$$
Thus any triangular array with rows converging empirically in $W_p$ gives the same limit in $L^p$.
We need no compatibility of the maps $G_n$ under repetition of entries.

\subsection*{Relation to earlier work}
For a single space, the metric alone and $p=1$, the deterministic existence theorem is classical.
A symmetric contractive midpoint yields a conical bicombing by dyadic subdivision, and a complete space with a conical bicombing admits a contracting barycenter.
See Basso \cite[Theorems 2.6 and 2.7]{Ba} for this equivalence and the work of Es-Sahib and Heinich, Navas and Descombes.
We adapt the deletion construction and subset comparison of Descombes \cite[Theorem 2.1, Lemma 2.2 and Proposition 2.4]{De}.
Lawson and Lim \cite[Lemma 3.1]{LL} discuss the passage from means to means compatible with repetitions under a replication limit hypothesis.
Here the outputs are random points and the coupling of operations of different arities is essential.
The first call in each recursion reuses all earlier randomness.
This permits comparisons with a random point already produced by the construction.

For finite spaces \eqref{eq:columns} is related to symmetric fractional polymorphisms in valued constraint satisfaction.
For finite-valued languages on a finite domain the binary criterion for exactness of the basic linear programming relaxation is known \cite[Theorem 5]{KTZ}, \cite[Theorem 4]{TZ}.
General-valued languages require care even on a finite domain \cite[Theorem 1 and Example 5]{KTZ}.
Our hypotheses include the metric cost, and our finite tests allow prescribed constants.
For infinite domains see Schneider and Viola \cite[Theorem 4.2]{SV} on expressibility and Bodirsky, Semani\v sinov\'a and Lutz \cite[Section 6]{BSL} on probability measures on operations.
We work with classes of random variables for each input.
We impose no common exceptional set for all inputs and obtain no algorithmic complexity bound.

Sections \ref{sec:deletion} and \ref{sec:limit} prove the existence and comparison results.
Section \ref{sec:line} gives the equality case.
Section \ref{sec:finite} characterizes existence by finite tests with a tightness requirement, which can be dropped on proper spaces.
Section \ref{sec:uses} gives applications.
A Lean file in the source archive verifies the metric convergence argument under geometric estimates, selected finite-sum and limit steps of the comparison, and the binomial identity in Example \ref{ex:sharp}.

\section{Deletion with a common random parameter}\label{sec:deletion}

We first explain how to apply a random operation to random inputs.
The issue arises even for two arguments.
An operation taking values in $L^p$ specifies a class for each input, and the inputs used at the next step can range over an uncountable set.

\begin{lemma}\label{lem:eval}
    Suppose that operations of arity $r$ satisfy \eqref{eq:columns} with $n=r$ on a probability space $S$ and fix constant lists.
    Given random columns on a probability space $T$ with entries in the respective $L^p$ spaces, we may apply the operations using the same independent parameter in $S$.
    The outputs are well defined in $L^p(T\times S)$ with values in the respective spaces.
    The inequality holds conditionally on the entire first factor $T$.
\end{lemma}

\begin{proof}
    By the metric cost, the operation on $X$ is $1$-Lipschitz into $L^p(S;X)$ when $X^r$ carries the normalized $\ell^p$ product metric.
    Restrict the inputs to a separable subset containing their essential range.
    At step $j$ replace an input by the first member of a fixed countable dense set within $2^{-j}$ of it.
    For the images of the countably many approximants choose measurable representatives with separable ranges.
    This gives jointly measurable functions of the input and the parameter.
    For each fixed input the sum of the $L^1$ distances of successive approximations is finite.
    Hence the functions converge almost surely in $X$, and the limit represents the prescribed $L^p$ class by the Lipschitz bound.
    Set the value to a chosen base point wherever convergence fails.
    The resulting function is measurable with separable range, since all the ranges lie in one separable closed subspace.

    By Fubini's theorem the resulting class on the product is independent of these choices.
    Comparison with a constant list at a base point gives the moment bound.
    For each fixed input we may apply \eqref{eq:columns} to the exact classes represented by these functions and integrate in the fresh parameter.
    This last detail allows costs infinite off a closed relation, since the rounded inputs need not satisfy the relation.
\end{proof}

All finite tests below can be treated on separable ranges in this way.
Completeness of the metric $L^p$ spaces used below follows by taking a subsequence with summable successive $L^p$ distances and applying completeness pointwise and Fatou's lemma.

\begin{proposition}\label{prop:delete}
    The operations $G_n$ of \eqref{eq:columns} can be constructed on a common space with increasing parameter $\sigma$-fields $\HH_n$ such that $G_n$ is $\HH_n$-measurable.
    For $n>m\ge1$, an $\HH_m$-measurable $Y\in L^p(\Omega;X)$ and a deterministic list $u\in X^n$,
    \begin{equation}\label{eq:subset}
        \E\bigl[c_X(G_n(u),Y)\mid\HH_m\bigr]
        \le \binom nm^{-1}\sum_{\abs I=m} c_X(G_m(u|_I),Y)
        \quad\text{a.s.}
    \end{equation}
    The sum is over subsets of $\{1,\ldots,n\}$, with entries taken in increasing index order.
\end{proposition}

\begin{proof}
    Let $\HH_1$ be trivial, $G_1$ the identity and $G_2=F$ with its original parameter in $\HH_2$.
    Suppose $n\ge3$ and the operations through $G_{n-1}$ have been constructed.
    Starting at $U_i^0=u_i$, update all positions simultaneously by
    \begin{equation}\label{eq:iter}
        U_i^{k+1}=G_{n-1}^{[k]}\bigl((U_j^k)_{j\ne i}\bigr).
    \end{equation}
    The first operation $G_{n-1}^{[0]}$ is exactly the one already constructed, using its original parameters.
    For each $k\ge1$ we use a fresh independent copy of the entire mechanism for $G_{n-1}$.
    At a given step the same copy is used at every position, on every list and in every space.
    Take $\HH_n$ to include the previous parameters and precisely these new copies.
    Only countably many copies of the initial parameter space are required.

    If $i\ne j$, the two lists in \eqref{eq:iter} can be matched in $n-2$ places.
    Symmetry and the metric cost give
    $$
        \E c_X(U_i^{k+1},U_j^{k+1})
        \le \frac1{n-1}\E c_X(U_i^k,U_j^k).
    $$
    At the first step the inputs are fixed.
    At later steps Lemma \ref{lem:eval} applies conditionally on the past.
    Comparing with a constant list at $U_i^k$ gives
    $$
        \E c_X(U_i^{k+1},U_i^k)
        \le \frac1{n-1}\sum_{j\ne i}\E c_X(U_j^k,U_i^k).
    $$
    Iterating the two bounds shows that the successive $L^p$ distances are bounded by the diameter of the list times $(n-1)^{-k/p}$.
    All positions converge in $L^p$ to the same $G_n(u)$.
    Permuting the input permutes the positions at every step, so the limit is symmetric.
    Constant inputs remain constant.

    Run the recursion on all rows of a cost test.
    The average over positions of the expected column costs is nonincreasing, since each position occurs in exactly $n-1$ of the lists and \eqref{eq:columns} holds at arity $n-1$.
    A common almost surely convergent subsequence for the finitely many positions and rows, lower semicontinuity and Fatou's lemma prove \eqref{eq:columns} at arity $n$.

    To prove \eqref{eq:subset}, first let $m=n-1$.
    After the first update the average of $c_X(U_i^1,Y)$ is precisely the right side.
    At each further update the conditional expected average cost against $Y$ can only decrease, by comparison with the constant list at $Y$.
    Here $Y$ is known before each of those updates.
    Conditioning on $\HH_{n-1}$ and taking the limit gives the claim, since convergence in $L^p$ gives convergence of the distance powers in $L^1$.
    For $n=2$ and $m=1$ the assertion follows directly from \eqref{eq:two}.
    Now use the tower property down to $\HH_m$.
    Each $m$-element subset occurs equally often under successive uniform deletions.
\end{proof}

There is a useful version allowing several rows and a random parameter.
Let $D$ be a complete metric space, let $Y$ be a strongly measurable $\HH_m$-measurable $D$-valued variable and let
$$
    h\colon X_1\times\cdots\times X_l\times D\to[0,\infty]
$$
be lower semicontinuous.
Suppose that, for every fixed $y$, the cost $h(\cdot,y)$ satisfies \eqref{eq:two} for the given operations.
This includes the case in which some arguments of a cost are held constant, by idempotence.
For a list $\mathbf u$ of columns write $G_n[\mathbf u]$ for the tuple of row outputs.

\begin{corollary}\label{cor:conditional}
    With this notation, for deterministic columns and $n\ge m$,
    \begin{equation}\label{eq:frozen}
        \E\bigl[h(G_n[\mathbf u],Y)\mid\HH_m\bigr]
        \le \binom nm^{-1}\sum_{\abs I=m} h(G_m[\mathbf u|_I],Y).
    \end{equation}
\end{corollary}

\begin{proof}
    The proof of \eqref{eq:columns} works for every fixed $y$, with the same operations.
    After the first update in \eqref{eq:iter} condition on the past, which includes $Y$, and use this inequality for its realized value.
    The representative argument in Lemma \ref{lem:eval} applies on the separable ranges of all the inputs and $Y$.
    Conditional Fatou along a common almost surely convergent subsequence gives the one-deletion inequality.
    The initial comparison for $n=2$ uses \eqref{eq:two}, since $\HH_1$ is trivial.
    The rest follows by the tower property as before.
\end{proof}

\begin{example}\label{ex:independent}
    The first call cannot simply be replaced by an independent copy in this proof.
    On $\{0,1\}$ choose minimum or maximum by a fair bit, take $u=(0,0,1)$ and $Y=G_2(0,1)$.
    The first update gives either three zeros or two ones and one zero.
    The expected fraction of ones is preserved by each subsequent update, so $\Prob(G_3(u)=1)=1/3$.
    With the original bit, $G_3(u)=1$ requires $Y=1$, and the probability of disagreement is $1/6$.
    With an independent first bit and fresh randomness thereafter, it is $1/2$.
    The expectation of the right side of \eqref{eq:subset} is $1/6$ in either case.
\end{example}

\section{From lists to laws}\label{sec:limit}

Fix one space $X$ for the moment.
At equal arities we may permute one list to obtain
\begin{equation}\label{eq:matching}
    \E c_X(G_m(u),G_m(v))\le W_p(\nu_u,\nu_v)^p .
\end{equation}
Indeed, split repeated atoms into equally weighted labelled copies, distributing the mass of each pair of atoms uniformly among its copies.
After multiplication by $m$ the coupling matrix is doubly stochastic, so the minimum is attained by a permutation by the Birkhoff--von Neumann theorem.
Now apply \eqref{eq:columns}.

\begin{lemma}\label{lem:compare}
    If $u\in X^n$, $v\in X^m$ and $n\ge m$, then for any $\mu\in\PP_p(X)$
    \begin{equation}\label{eq:compare}
        d_{p,\Omega}(G_n(u),G_m(v))
        \le W_p(\nu_u,\mu)+\bigl(\E W_p(\widehat\mu_m,\nu_v)^p\bigr)^{1/p}.
    \end{equation}
\end{lemma}

\begin{proof}
    Take expectations in \eqref{eq:subset} with $Y=G_m(v)$ and use \eqref{eq:matching}.
    For a uniform $m$-element subset $I$ we obtain
    $$
        \E c_X(G_n(u),G_m(v))\le \E W_p(\nu_{u|_I},\nu_v)^p.
    $$
    The same bound holds for $n=m$.

    We give the sampling comparison needed here, in the spirit of Hoeffding \cite[Theorem 4]{Ho}.
    Draw $m$ indices independently and uniformly from $\{1,\ldots,n\}$.
    Complete the set of distinct indices to an $m$-element set $I$ by choosing the missing elements uniformly without replacement from its complement.
    By permutation invariance $I$ is uniform and, conditionally on $I$, each original draw is uniform on $I$.
    Hence $\nu_{u|_I}$ is the conditional mean of the empirical measure $\widehat{\nu_u}_m$ of the draws.
    Mixing transport plans proves convexity of $W_p(\cdot,\nu_v)^p$.
    Consequently
    $$
        \E W_p(\nu_{u|_I},\nu_v)^p\le \E W_p(\widehat{\nu_u}_m,\nu_v)^p .
    $$

    Take $m$ independent copies of any coupling of $\nu_u$ and $\mu$.
    Matching observations by index bounds $\E W_p(\widehat{\nu_u}_m,\widehat\mu_m)^p$ by the cost of the coupling.
    Use the triangle inequality in $W_p$, Minkowski's inequality and the infimum over couplings.
\end{proof}

\begin{proof}[Proof of Theorems \ref{th:main} and \ref{th:sample}, except for sharpness]
    We first check that $e_m(\mu)\to0$.
    For a law on $s$ points of diameter $D$ with masses $q_i$, one can move the unmatched mass at unit cost at most $D^p$.
    The variance of each empirical frequency gives
    $$
        e_m(\mu)^p\le\frac{D^p}{2\sqrt m}\sum_{i=1}^s\sqrt{q_i(1-q_i)}
        \le\frac{D^p}2\sqrt{\frac{s-1}m}.
    $$
    For a general law, first choose a compact set outside which the integral of the $p$-th power of the distance to a base point is small.
    Approximate on the compact set by a finite net and send the rest to the base point.
    This yields finitely supported laws $\nu$ arbitrarily close in $W_p$.
    Coupling samples by index as above gives $e_m(\mu)\le 2W_p(\mu,\nu)+e_m(\nu)$, as required.

    Choose lists $u_n$ of length $n$ such that $W_p(\nu_{u_n},\mu)\to0$.
    Their existence follows from the estimate on $e_n$.
    By \eqref{eq:compare}, for $n\ge m$,
    $$
        d_{p,\Omega}(G_n(u_n),G_m(u_m))
        \le W_p(\nu_{u_n},\mu)+e_m(\mu)+W_p(\mu,\nu_{u_m}).
    $$
    The limit in $L^p$ exists and is independent of the lists by \eqref{eq:matching}.
    Denote it by $Q_X\mu$.
    Constant lists give $Q_X\delta_x=x$.
    Keeping $m,v$ fixed in \eqref{eq:compare} and letting $n\to\infty$ proves \eqref{eq:sample}.

    Finally fix a coupling $\pi$ in \eqref{eq:all} with $\int\varphi\,d\pi=b<\infty$.
    Take independent columns of law $\pi$.
    There are deterministic realizations of $n$ columns for which all row measures converge to their marginals in $W_p$ and the mean column cost converges to $b$.
    Indeed the expected sum of the $p$-th powers of the row errors tends to zero by the preceding argument.
    The mean cost converges in $L^1$ by truncation, since for the costs truncated at $M$ the mean absolute deviation of the average is at most $M/\sqrt n$.
    Choose a realization for each $n$ with the sum of the errors at most its expectation plus $1/n$ and with every cost finite.

    For these deterministic lists the left side of \eqref{eq:columns} involves row outputs converging in $L^p$ to the corresponding $Q_{X_i}\mu_i$.
    Passing to a common almost surely convergent subsequence and applying Fatou proves \eqref{eq:all}.
    The case $b=\infty$ is immediate.
\end{proof}

The comparison with a random point from an earlier stage also persists in the limit.
Here and below the sampling variables are independent of all the operation parameters.

\begin{proposition}\label{prop:mixed}
    Under the assumptions of Corollary \ref{cor:conditional}, let $\mathbf Z^1,\ldots,\mathbf Z^m$ be independent columns of law $\pi$ with marginals $\mu_i\in\PP_p(X_i)$.
    Then almost surely
    \begin{equation}\label{eq:mixed}
        \E\bigl[h((Q_{X_i}\mu_i)_i,Y)\mid\HH_m\bigr]
        \le \E\bigl[h(G_m[\mathbf Z^1,\ldots,\mathbf Z^m],Y)\mid\HH_m\bigr].
    \end{equation}
\end{proposition}

\begin{proof}
    Integrate \eqref{eq:frozen} over $n$ independent columns of law $\pi$.
    This is justified by Lemma \ref{lem:eval}, or by first integrating against the indicator of an arbitrary event in $\HH_m$.
    Each term on the right has the same conditional expectation, the right side of \eqref{eq:mixed}.
    For a row of law $\mu$, \eqref{eq:sample} bounds the $L^p$ distance from its output to $Q_X\mu$ by $2e_n(\mu)$, by taking a second independent sample.
    Use conditional Fatou along a common almost surely convergent subsequence.
\end{proof}

\subsection*{A nonsymmetric starting operation}
The binary hypothesis can be relaxed without changing the conclusion of Theorem \ref{th:main}.

\begin{proposition}\label{prop:asym}
    Suppose that $B_X\colon X^2\to L^p(\Omega_0;X)$ are idempotent and satisfy \eqref{eq:two} with right side $a\varphi(\mathbf x)+(1-a)\varphi(\mathbf y)$ for a common $0<a<1$.
    Suppose also that for each $X$ some $0\le q_X<1$ satisfies
    $$
        \E c_X(B_X(x,y),B_X(y,x))\le q_X c_X(x,y).
    $$
    Then a synchronous reconstruction exists.
\end{proposition}

\begin{proof}
    Starting with $(U_0,V_0)=(x,y)$, use fresh copies at successive steps and the same copy in both components of
    $$
        (U_{k+1},V_{k+1})=(B_X^{[k]}(U_k,V_k),B_X^{[k]}(V_k,U_k)).
    $$
    The expected mutual cost is at most $q_X^k c_X(x,y)$.
    Comparison with a constant pair bounds each expected increment cost by $(1-a)q_X^k c_X(x,y)$.
    The $p$-th roots are summable, so both sequences have the same $L^p$ limit.
    It is symmetric and fixes the diagonal.
    Running the construction on two columns, the sum of their expected costs cannot increase, because the two weighted bounds add up to the previous sum.
    Fatou gives \eqref{eq:two} for the limit.
\end{proof}

A single identity at a higher arity also suffices.
Suppose that idempotent operations $H_X$ of arity $r$ on one probability space satisfy \eqref{eq:columns} with the average replaced by common positive weights $w_1,\ldots,w_r$ of sum one.
Suppose there are distinct patterns $s,t\in\{0,1\}^r$ such that, for every $X$ and $z_0=x,z_1=y$ in $X$,
$$
    H_X(z_{s_1},\ldots,z_{s_r})=H_X(z_{t_1},\ldots,z_{t_r})\quad\text{in }L^p.
$$
Unless all spaces are singletons, neither pattern is constant.
Indeed, a constant pattern would contradict the metric inequality for the other pattern compared with the opposite constant list.
Use the left side as $B_X(x,y)$ with $a=\sum_{s_j=0}w_j$.
Comparing the right side with the pattern complementary to $s$ gives $q_X=\sum_{s_j=t_j}w_j<1$ in Proposition \ref{prop:asym}.
In particular a symmetric operation of any one arity $r\ge2$ with equal weights suffices.

\section{Equality on the line}\label{sec:line}

Let $X=\R$ and choose $F$ to be the minimum or the maximum with equal probabilities.
For $a\le b$ and $s\le t$,
$$
    \abs{a-s}^p+\abs{b-t}^p\le \abs{a-t}^p+\abs{b-s}^p ,
$$
since $x\mapsto\abs{x-s}^p-\abs{x-t}^p$ is nondecreasing by convexity.
This proves \eqref{eq:two} for $c_X$ and, by uncrossing, optimality of matching two sorted lists in order.
We can also include the graphs of all continuous nondecreasing maps, as well as both $f$ and $1-f$ for every continuous $f\colon\R\to[0,1]$.
For the latter two costs the binary inequality holds with equality.
It follows from \eqref{eq:columns} and \eqref{eq:all} that $G_n(u)$ has law $\nu_u$ and $Q\mu$ has law $\mu$.

Write $u_{(j)}$ for the $j$-th smallest entry of a list, counting repetitions.
For every $m$ put
$$
    R_m=G_m(1,\ldots,m).
$$
Here the list consists of the first $m$ positive integers.
The variable $R_m$ is uniform on $\{1,\ldots,m\}$.
For every fixed list $v$ of length $m$,
\begin{equation}\label{eq:rank}
    G_m(v)=v_{(R_m)}\quad\text{a.s.}
\end{equation}
Indeed, use symmetry and the graph cost of a nondecreasing piecewise linear map taking $j$ to $v_{(j)}$.

\begin{proposition}\label{prop:order}
    Let $Z_1,\ldots,Z_m$ be independent observations of law $\mu$, independent of the operation parameters.
    For every bounded continuous $f$,
    \begin{equation}\label{eq:order}
        \E[f(Q\mu)\mid\HH_m]=\sum_{j=1}^m\ind_{\{R_m=j\}}\E f(Z_{(j)}) .
    \end{equation}
    In particular \eqref{eq:sample} is an equality.
\end{proposition}

\begin{proof}
    By rescaling, suppose $0\le f\le1$.
    Apply \eqref{eq:mixed} to $f$ and $1-f$ with a constant auxiliary variable.
    The two inequalities force equality.
    Formula \eqref{eq:rank}, independence and Fubini give \eqref{eq:order}.

    For a fixed list $v$ apply \eqref{eq:order} separately to the truncations of $x\mapsto\abs{x-v_{(j)}}^p$ on the events $\{R_m=j\}$ and use monotone convergence.
    By uniformity of $R_m$ and optimal matching in order,
    $$
        \E\abs{Q\mu-G_m(v)}^p
        =\av m \E\abs{Z_{(j)}-v_{(j)}}^p
        =\E W_p(\widehat\mu_m,\nu_v)^p .
    $$
    This proves the last assertion of Theorem \ref{th:sample}.
\end{proof}

The ranks themselves admit a simple description.
Conditionally on $\HH_m$ and $R_m=j$, the next rank is $j+1$ with probability $j/(m+1)$ and $j$ otherwise.
Indeed, use \eqref{eq:frozen} with one row and the two complementary costs $f,1-f$ on the ordered list $1,\ldots,m+1$.
The $j$-th entry after deletion is $j+1$ exactly when one of the first $j$ entries was deleted.
Thus the rank evolution is the usual two-color P\'olya urn starting with one ball of each color, with counts $R_m$ and $m+1-R_m$.

\begin{example}\label{ex:sharp}
    Let $\mu$ be the uniform law on $\{0,1\}$ and let $v$ contain $r$ zeros and $r$ ones.
    For $K$ binomial with parameters $2r$ and $1/2$, Proposition \ref{prop:order} gives
    $$
        \Prob\{Q\mu\ne G_{2r}(v)\}
        =\E\left|\frac{K}{2r}-\frac12\right|
        =\frac{\binom{2r}r}{2^{2r+1}} .
    $$
    The last equality follows by summing
    $$
        (k-r)\binom{2r}k
        =r\left(\binom{2r-1}{k-1}-\binom{2r-1}k\right)
    $$
    over $k>r$ and using symmetry.
    This is of order $r^{-1/2}$ by Stirling's formula, for every $p$.
    At $r=1$ the probability is $1/4$, even though the input law is exactly $\nu_v$.
    This measures the error of the deletion construction.
    On the two-point space with just the metric cost there is also a reconstruction agreeing with $F$ on the pair.
    Choose $U$ uniformly in the lower half of $[0,1]$ when $F$ takes the maximum and in the upper half otherwise.
    Then $U$ is uniform on $[0,1]$ and $Q'\nu=\ind_{\{U\le\nu(\{1\})\}}$ realizes the optimal mismatch probability between any two laws.
\end{example}

\section{Finite tests and tightness}\label{sec:finite}

We now characterize the existence of the binary operation without assuming any given probability space.
A finite problem has variables $z_v$ of prescribed types $X_v$.
Some variables may be fixed at prescribed points.
Its cost is a finite sum
$$
    C(z)=\sum_j w_j\varphi_j(z_{v_{j,1}},\ldots,z_{v_{j,l_j}}),\qquad w_j>0 .
$$
A relaxation gives each variable a law $\mu_v\in\PP_p(X_v)$, using the corresponding point mass at a fixed variable.
For each term it supplies a coupling of the laws of its arguments.
Only the marginals must agree, even for repeated occurrences of a variable.
Let $b$ denote the weighted sum of the costs of these couplings and suppose $b<\infty$.

In a \emph{pair test} each variable has a uniform pair $u_v=\{x_v,y_v\}$, repetitions allowed, and each coupling consists of two equally weighted columns.
Their order in a row may change with the term.
If a reconstruction exists, evaluating it once on all variables bounds the expectation of $C$ by $b$ for every relaxation.
Thus some deterministic assignment respecting the fixed values has $C(z)\le b$.

\begin{theorem}\label{th:tight}
    A synchronous reconstruction exists if and only if the following condition holds.
    For each space $X$, unordered pair $u$ in $X$ and integer $k\ge1$ one can choose a compact set $K_{X,u,k}\subset X$ so that every pair test, with any finite collection of additional penalties of weights $a_{v,k}>0$, has an assignment respecting the fixed values with
    \begin{equation}\label{eq:tight}
        C(z)+\sum_{v,k}a_{v,k}\ind_{\{z_v\notin K_{X_v,u_v,k}\}}
        \le b+\sum_{v,k}a_{v,k}2^{-k}.
    \end{equation}
    It suffices to test positive rational weights throughout.
\end{theorem}

The compact sets are chosen before the finite problem.
They are shared by all occurrences of the same pair across all problems.
There is no uniform compact set requirement over the input pairs.

\begin{proof}
    For necessity use the law of $Q_X(\tfrac12(\delta_x+\delta_y))$.
    It is Radon, since a strongly measurable variable in a complete metric space is essentially supported on a separable complete subspace.
    For each $k$ choose a compact set of probability at least $1-2^{-k}$.
    Taking expectations gives the assertion.

    Conversely, introduce one coordinate for each index $i=(X,\{x,y\})$ with $x\ne y$.
    On a repeated pair use the fixed value $x$.
    Each binary test \eqref{eq:two} with a finite right side now asks for an inequality
    \begin{equation}\label{eq:requirements}
        \int h_j(z)\,d\eta(z)\le b_j,
    \end{equation}
    where $h_j$ is a nonnegative lower semicontinuous function of finitely many coordinates, evaluated with the prescribed repetitions and constants.
    We seek one probability measure $\eta$ satisfying all the requirements.
    Add the penalty indicators with bounds $2^{-k}$ as separate requirements.
    A finite positive rational combination of these requirements is a test of the form \eqref{eq:tight}, with a single variable for each index.
    A term consisting only of a penalty can be tested using the zero cost $c_X(z_v,z_v)$ with two identical rows.

    Embed each $X$ into a compact Hausdorff space $\widehat X$ as a dense subspace, for instance by taking the closure of its image under the coordinates $d_X(x,a)/(1+d_X(x,a))$, $a\in X$.
    These coordinates recover the open balls.
    Let $K$ be the compact product of the resulting spaces over the indices.
    On the relevant finite product, extend a cost $h$ from its original domain $A$ by
    $$
        \widetilde h(z)=\sup_{V\ni z}\inf_{u\in V\cap A}h(u),
    $$
    using open neighborhoods.
    This extension is lower semicontinuous and agrees with $h$ on $A$.
    Extend each penalty by the indicator of the complement of the same compact set.

    The Radon probability measures on $K$ form a compact convex space in the weak star topology by the Riesz representation theorem and Banach--Alaoglu.
    Integration of a nonnegative lower semicontinuous function is lower semicontinuous there.
    Indeed its integral is the supremum of integrals of continuous minorants, by inner regularity and Urysohn's lemma applied to finitely many open level sets.

    Impose \eqref{eq:requirements} for every extension truncated at every positive integer.
    For a finite list of these bounded functions $g_1,\ldots,g_s$ consider
    $$
        D=\left\{t\in\R^s:\ \int g_j\,d\eta\le t_j
        \text{ for some common }\eta,\ 1\le j\le s\right\}.
    $$
    This set is convex, closed by compactness and lower semicontinuity, and closed under addition of nonnegative vectors.
    If the vector of bounds were outside $D$, strict separation would give nonnegative weights with
    $$
        \inf_{z\in K}\sum_j w_j g_j(z)>\sum_j w_j b_j ,
    $$
    by testing point masses.
    Boundedness allows us to perturb the weights to strictly positive rationals.
    Restricting to the original spaces and removing the truncations preserves the gap and contradicts \eqref{eq:tight}.
    Thus every finite list is feasible.
    Compactness and monotone convergence give one $\eta$ satisfying all untruncated requirements.

    For each coordinate $i$ separately, the union of its compact sets has full measure.
    This union is Borel in $\widehat X$ and separable in $X$.
    Replace the coordinate by a fixed point off this union.
    The resulting variable is strongly measurable, even if the embedded copy of $X$ itself has not been shown to be Borel.
    Its $p$-th moment is finite by the metric requirement against a repeated pair at a base point.
    Each test involves only finitely many coordinates and so survives these changes almost surely.
    We have obtained \eqref{eq:two} on $(K,\eta)$, with symmetry built into the indexing.
    Theorem \ref{th:main} completes the proof.
\end{proof}

\begin{corollary}\label{cor:proper}
    If all the spaces are proper, the following are equivalent.
    \begin{enumerate}
        \item A synchronous reconstruction exists.
        \item Every relaxation of finite cost $b$ admits a deterministic assignment of cost at most $b$.
        \item In every pair test with positive rational weights the infimum of the deterministic costs is at most $b$.
    \end{enumerate}
    In particular failure has a finite witness with a strictly positive gap.
\end{corollary}

\begin{proof}
    Only the implication from (3) to (1) remains.
    For each index $i$ choose a base point $o$ and a positive rational $\alpha_{i,k}$ so small that
    $$
        \alpha_{i,k}\tfrac12(c_X(x,o)+c_X(y,o))\le2^{-k}.
    $$
    Take the compact set to be the closed ball about $o$ of radius $\alpha_{i,k}^{-1/p}$.
    Its penalty is bounded by $\alpha_{i,k}c_X(z_i,o)$, which can be included as a metric term with a fixed variable.
    Thus (3) gives the infimum version of \eqref{eq:tight}.
    This suffices for the separation argument, which gives a strict gap.
\end{proof}

\begin{remark}
    The same corollary holds if each space is metrically separable and admits a weaker topology induced by an embedding into a compact Hausdorff space, with all closed metric balls compact in that topology.
    Assume that all costs, including the metric costs, are lower semicontinuous for the corresponding product topologies.
    Use the same balls and the same separation proof in the weaker compactification.
    The space is a countable union of these compact balls about a base point with radii tending to infinity, and every metric open set is a countable union of closed metric balls by separability.
    Thus the recovered variables are measurable for the metric topology.
    This covers weakly closed subsets of separable reflexive Banach spaces with weakly lower semicontinuous costs.
\end{remark}

\section{Applications}\label{sec:uses}

\subsection*{Invariant laws}
The graph costs allow us to treat an arbitrary family of maps on the same space.

\begin{proposition}\label{prop:fixed}
    Suppose that \eqref{eq:two} holds with the graph costs of a family $\mathcal S$ of Lipschitz self-maps of $X$.
    For $\mu\in\PP_p(X)$, $T_1,\ldots,T_s\in\mathcal S$ and positive $w_i$ there exists $x\in X$ with
    $$
        \sum_{i=1}^s w_i d_X(x,T_i x)^p
        \le\sum_{i=1}^s w_i W_p(\mu,(T_i)_*\mu)^p.
    $$
    If $\mu$ is invariant under $\mathcal S$, the whole family has a common fixed point.
    For nonexpansive maps an invariant Radon probability measure suffices without a moment assumption.
\end{proposition}

\begin{proof}
    For $Z=Q_X\mu$ we have $T_iZ=Q_X((T_i)_*\mu)$ almost surely.
    Apply \eqref{eq:contract}, sum and choose a realization.
    For a common invariant law the support of the law of $Z$ is nonempty and lies in each closed fixed point set.
    This also works for an uncountable family.

    Now suppose the maps are nonexpansive and $\nu$ is an invariant Radon probability measure.
    Choose $z$ in its support.
    For every finite composition $S$, including the identity, and $r>0$,
    $$
        \nu(B(Sz,r))\ge\nu(B(z,r))>0.
    $$
    Thus the orbit is totally bounded, since any family of disjoint balls of a fixed radius centered on the orbit has bounded cardinality.
    Its closure $A$ is compact and forward invariant.
    The open unit neighborhood $H$ of $A$ is bounded, has positive measure and satisfies $H\subseteq T^{-1}H$ for all $T\in\mathcal S$.
    By invariance the difference is null for each $T$.
    The normalized restriction of $\nu$ to $H$ is therefore a common invariant law with finite moments.
\end{proof}

\subsection*{Trees}
Let $X$ be the vertex set of a tree with the graph distance and a fixed proper two-coloring.
Use $p=1$.
We use the two midpoint operations of Hirai \cite[Example 13]{Hi}, allowing leaves as well.
For endpoints $x,y$ take the middle vertex of their path if it is unique.
Otherwise choose one of the two middle vertices by a common fair choice of color.
The operation commutes with every color-preserving isometric embedding into another such tree.

Moving $x$ across one edge while fixing $y$ adds or removes one edge of the path.
One of the two midpoints is then a single vertex and the other rule selects that vertex or a neighbor with equal probabilities.
The expected change is $1/2$.
Summing along paths, using the same bit throughout, proves \eqref{eq:two} for the distance.
Theorem \ref{th:main} applies, also to the graph distance raised to $1/p$ with exponent $p$.
The star in the introduction admits all leaf permutations as symmetries of this construction.
Consequently the uniform law on its leaves must be sent to the center almost surely, since the center is their only common fixed point.
No lattice structure on its four vertices admits all of them as automorphisms, since a finite nontrivial lattice has two distinct distinguished endpoints.
Allowing the flip of a single edge as a self-map of the two-vertex tree would preclude reconstruction by Proposition \ref{prop:fixed}.

\subsection*{Separate couplings of subspaces}
Let $V,W$ be finite-dimensional vector spaces over the same field.
For a linear map $B\colon V\to W$ put
$$
    e_B(S,T)=\dim(BS+T)-\dim T
    \qquad(S\in\Sub V,\ T\in\Sub W).
$$
For finitely supported laws $\mu,\nu$ on the two subspace lattices, write
$$
    D_B=\min_{\pi\in\Pi(\mu,\nu)}\int e_B(S,T)\,d\pi(S,T),
$$
where $\Pi(\mu,\nu)$ is the set of couplings.
The minimum exists by finite-dimensional compactness and may use a different coupling for every $B$.

\begin{proposition}\label{prop:space}
    There are random subspaces $S$ and $T$ on a common probability space, given respectively by functions of $\mu$ and of $\nu$ with the common parameter, such that
    \begin{equation}\label{eq:subspaces}
        \E\dim S=\int\dim\,d\mu,\qquad
        \E\dim T=\int\dim\,d\nu,\qquad
        \E e_B(S,T)\le D_B
    \end{equation}
    for every $B$.
    Consequently, for any finite list $B_1,\ldots,B_s$ and
    $$
        \Delta=\max_{H\le V}\left(\dim H-\dim\sum_{i=1}^s B_iH\right),
    $$
    we have
    \begin{equation}\label{eq:error}
        \int\dim\,d\mu-\int\dim\,d\nu\le \Delta+\sum_{i=1}^s D_{B_i}.
    \end{equation}
    The coefficient of the sum is optimal.
\end{proposition}

\begin{proof}
    On either lattice use $p=1$ and the rank metric
    $$
        d(H,K)=\dim H+\dim K-2\dim(H\cap K).
    $$
    The triangle inequality follows by intersecting both spaces with an intermediate subspace and applying the dimension formula there.
    The metric is bounded and uniformly discrete, hence complete.
    Use a fair bit to choose intersection or sum on both lattices.

    Write $a=(S,T)$ and $L(a)=BS+T$.
    For the coordinatewise meet and join,
    $$
        L(a\vee b)=L(a)+L(b),\qquad L(a\wedge b)\subseteq L(a)\cap L(b).
    $$
    Thus $\dim L(a)$ is submodular by the dimension formula.
    Subtracting $\dim T$ preserves submodularity, giving \eqref{eq:two} for $e_B$.
    It also holds for the rank metric, which is the sum of the two directed costs of the identity, and with equality for dimension and codimension.
    All these costs are continuous.
    Apply Theorem \ref{th:main} once to the whole family.
    Dimension and codimension force preservation of the mean dimension, and each map can use its own minimizing coupling in \eqref{eq:all}.
    This proves \eqref{eq:subspaces}.

    The image of $\sum_i B_i S$ in $W/T$ is the sum of the images of the individual subspaces.
    Hence
    $$
        \dim S-\dim T\le\Delta+\sum_{i=1}^s e_{B_i}(S,T).
    $$
    Taking expectations proves \eqref{eq:error}.
    For sharpness take all coordinate projections in dimension $s$, with $\mu=\delta_V$ and $\nu=\delta_{\{0\}}$ and $W=V$.
    Their sum as operators is the identity, so $\Delta=0$, while every $D_{B_i}=1$ and the left side equals $s$.
\end{proof}

When all $D_{B_i}$ vanish, \eqref{eq:error} recovers the separate-coupling lemma in \cite[Lemma 2.1]{Perm}.
For instance, take both input laws uniform on the two coordinate axes of a plane and the two maps to be the identity and the interchange of coordinates.
Each inclusion is feasible separately, but a common coupling with those laws would have to match an axis both to itself and to the other axis.
Choosing the whole plane or zero, with the same fair bit on both sides, preserves the expected dimensions and achieves both inclusions.

For comparison, consider orthogonal projections on $\mathbb C^2$ with the normalized trace norm $d(P,R)=\tfrac12\operatorname{Tr}\abs{P-R}$.
The following is the two-dimensional obstruction from \cite[Corollary 2.3]{Proj}.
Let $P_\pm$ project onto the lines spanned by $(\sqrt3/2,\pm1/2)$ and let $J=\operatorname{diag}(1,-1)$.
If \eqref{eq:two} holds for $d$ and the graph of conjugation by $J$, then $F(P_+,P_-)$ is fixed by conjugation almost surely, by symmetry.
It must therefore be one of the four diagonal projections.
The distance from $P_+$ to any of them is at least $1/2$, since for two lines the distance is the sine of the angle between them.
Yet comparison with the constant pair $P_+,P_+$ requires an expected distance at most $\tfrac12 d(P_+,P_-)=\sqrt3/4$.
Thus even this single symmetry obstructs the binary rule.

\end{document}